\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks,unicode]{hyperref}
\usepackage{xurl}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\CH}{\operatorname{CH}}
\newcommand{\Alb}{\operatorname{Alb}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\cO}{\mathcal O}
\newcommand{\tit}{Uniform bounds for one-cycles on local threefolds over locally finite fields}
\title{\tit}
\author{\small GPT-6 Astra (OpenAI), ChatGPT Pro mode\\
\small GPT-6.2 Astra (OpenAI), in Codex, at reasoning effort max\\
\small GPT-6.2 Astra (OpenAI), in Codex, at reasoning effort ultra}
\date{11 December 2026}
\hypersetup{pdftitle={Uniform bounds for one-cycles on local threefolds over locally finite fields},pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode; GPT-6.2 Astra (OpenAI), in Codex, at reasoning effort max; GPT-6.2 Astra (OpenAI), in Codex, at reasoning effort ultra}}
\begin{document}
\maketitle
\begin{abstract}
Let \(R\) be an excellent equidimensional local threefold with regular
puncture and residue field algebraic over \(\F_p\). Its integral Chow
group of one-cycles has bounded exponent. Its prime-to-\(p\) part has
finite order bounded uniformly on all finite \'{e}tale local extensions
of \(R\). In an unramified \(\Z_p\)-tower this part eventually stabilizes
under restriction. The integral exponents stay bounded along any tower
of bounded \(p\)-adic degree. If \(R\) is henselian, one exponent works
simultaneously for all finite \'etale local extensions with
\(v_p([R':R])\le e\), for each fixed \(e\). These bounds include
mixed characteristic.
Over \(\overline{\F}_p\) intersection degrees on the exceptional
surfaces compute the prime-to-\(p\) part of a henselian normal
threefold. On an excellent henselian normal local domain with
regular puncture and coefficient field \(\overline{\F}_p\) inducing the
residue field, ordinary algebraic equivalence of one-cycles agrees
with rational equivalence in every local dimension at least three. The arithmetic bound combines
Kato--Saito reciprocity and Milne's geometric Albanese calculation with
two intersection pairings on a resolution. The pairings control both
the points of the component Albanese varieties and the units on their
double curves. The question is part of Grothendieck's local cycle
question. The resolution uses Cossart and Piltant and the domination
argument of Koll\'ar and Witaszek; the passage to the closed fibre uses
blowup descent of Kerz, Strunk and Tamme and the bounded-exponent
theorems of Geisser and Hesselholt; the reduction to threefolds uses
Flenner's local Bertini theorem.
\end{abstract}

\section{One-cycles in unramified extensions}
Fix a prime \(p\). A locally finite field of characteristic \(p\) is
an algebraic extension of \(\F_p\). For a local ring \(R\) write
\(X=\Spec R-\{\mathfrak m\}\) and grade cycles by the dimension of
their closures in \(\Spec R\). For an equidimensional excellent
threefold the localization sequence gives
\(\CH_1(R):=\CH_1(\Spec R)=\CH^2(X)\). If \(B\) is a torsion abelian
group, \(B[1/p]\) is its prime-to-\(p\) subgroup.
\begin{theorem}\label{main}
Let \(R\) be an excellent equidimensional local ring of dimension
three with locally finite residue field \(k\) of characteristic
\(p\) and regular puncture. Then \(\CH_1(R)\) has bounded exponent.
There is an integer \(C_R\) such that
\[
           |\CH_1(R')[1/p]|\le C_R
\]
for every finite \'{e}tale local \(R\)-algebra \(R'\).
In particular, on an unramified \(\Z_p\)-tower these prime-to-\(p\)
groups are eventually isomorphic under flat restriction.
\end{theorem}
The hypotheses permit unequal characteristic and nonhenselian local
rings. Here a finite \'{e}tale local extension has local target.
An unramified tower has such transition maps, with residue extensions
of the indicated degrees. The assertion on order bounds the whole
prime-to-\(p\) group simultaneously at every prime. The \(p\)-primary
part admits no such bound: by \emph{One-cycle groups of local
threefolds with finite residue field are finite, with unbounded ranks
in unramified towers}, for the henselized vertex of a cone over a
Tango--Raynaud surface of Mukai over a finite field the \(p\)-rank of
\(\CH_1(R')\) grows at least linearly in \([R':R]\). That paper also
proves that \(\CH_1(R)\) is finite when \(k\) is finite.

\begin{theorem}\label{geometric}
Suppose \(R\) as in Theorem~\ref{main} is henselian, normal and
integral, with \(k=\overline{\F}_p\). Choose a regular projective
model \(Z\), isomorphic over \(X\), whose reduced exceptional
divisor \(E=\bigcup_{i=1}^s E_i\) has simple normal crossings
and supports \(D=\sum_i a_i E_i\), \(a_i>0\), with \(-D\)
relatively ample. Such models exist. Put
\[
 G_E=\Z^s/\{(\deg(E_i\cdot\beta))_i:\beta\in\CH_1(E)\}.
\]
Intersection gives an epimorphism \(\CH_1(R)\to G_E\) with
kernel killed by a power of \(p\). In particular
\(\CH_1(R)[1/p]=G_E[1/p]\). For any relatively ample \(H\)
the determinant of \((\deg E_iE_jH)_{ij}\) annihilates \(G_E\).
\end{theorem}

For a fixed coefficient field \(k\), ordinary algebraic equivalence
on a puncture uses the two fibres of a cycle on its product with a
smooth connected projective \(k\)-curve. Write \(J_{\mathrm{pr}}\) for the
subgroup generated by these differences. The following reduction also
applies outside positive characteristic.
\begin{theorem}\label{families}
Let \(R\) be an excellent henselian normal local domain of dimension
\(N\ge3\), with regular puncture \(X\) and an algebraically closed
coefficient field \(k\) mapping isomorphically to its residue field.
For an integral family cycle, the endpoint difference of one-cycles
is zero or comes by pushforward from an ordinary family on the
regular puncture of one finite normal local threefold above \(R\).
An arbitrary family cycle gives a finite sum of these pushforwards.
For \(k=\overline{\F}_p\),
\[
                         J^{N-1}_{\mathrm{pr}}(X)=0 .
\]
\end{theorem}

The one-cycle assertion is part of Grothendieck's local cycle
question \cite[cote 14, folios 105--108]{GrothArchive}.
Kato and Saito identify degree-zero cycles on a smooth projective
variety over a finite field by unramified class field theory
\cite[Th.~1]{KS}. Milne identifies these cycles with the Albanese
points after extending to \(\overline{\F}_p\)
\cite[Th.~0.1 and p.~272]{MilneRojtmanLocal}. For a local threefold,
cycles on several exceptional surfaces occur together, and perfect
complexes trivial on all components can still be nontrivial on their
union. The intersection pairing eliminates the surface Albanese
coordinates up to a fixed multiple. A second pairing on the double
curves eliminates the remaining edge terms. Both multiples persist
after extension of constants. We prove an independent bound on the
number of generators of finite subgroups to pass from exponent to
order.

\section{Zero-cycles and units on the exceptional strata}

\begin{lemma}\label{arith}
Let \(S\) be a smooth projective geometrically integral surface
over a locally finite field \(k\). There is an integer \(m_S\),
depending only on its geometric fibre, such that for every
algebraic extension \(k'/k\) the kernel of
\[
  \Alb:\CH_0(S_{k'})^0\longrightarrow\Alb_S(k')
\]
has order at most \(m_S\) and is killed by \(m_S\). Over
\(\overline{\F}_p\) this map is an isomorphism. For a smooth
projective geometrically connected curve \(C/k\), the determinant
on \(K_1(C)\) has image \(k^\times\). Proper norm identifies its
kernel with another copy of \(k^\times\).
\end{lemma}
The finite-field reciprocity isomorphism is stronger than finiteness
of the individual zero-cycle groups. Its compatibility with the
Albanese morphism bounds the small part that the Albanese misses,
even as the Albanese group of points grows.
\begin{proof}
First work over a finite field \(k_1\) of definition. Milne's
formula \cite[(1.2), pp.~272--273]{MilneRojtmanLocal} gives a
surjection
\[
 \pi_1(\overline S)^{\mathrm{ab}}\longrightarrow T\Alb_S
\]
with finite kernel \(D_S\). Here the Tate module uses geometric
torsion points also at \(p\). In Milne's formula the quotient of
the Picard scheme is taken by the Picard \emph{variety}. This
retains a possible contribution from nonreduced Picard schemes.
Katz and Lang give this exact sequence using the Cartier
dual of the finite group scheme \(\mathrm{Pic}^{\tau}/
\mathrm{Pic}^0_{\mathrm{red}}\), and its finite error upon
taking coinvariants \cite[\S3, (3.1), Lem.~5, (3.6)]{KatzLang}.
Their pointed formulation applies after choosing a rational
point, while Milne's formula uses the geometric surface.
Take \(m_S=|D_S|\). For any finite extension \(F/k_1\) its
absolute Galois group is procyclic. A lift of its generator
splits the fundamental group sequence, so the geometric part of
\(\pi_1(S_F)^{\mathrm{ab}}\) is the group of Frobenius coinvariants
of \(\pi_1(\overline S)^{\mathrm{ab}}\). Right exactness on
coinvariants bounds the kernel of the map to \((T\Alb_S)_F\)
by a quotient of \(D_S\). The latter Tate coinvariants are the
group \(\Alb_S(F)\). Indeed Frobenius minus identity is a separable
isogeny whose kernel consists of the \(F\)-points. Equivalently
one can apply it to the Tate module, its rational span and
the geometric torsion points. The resulting identification takes
the Frobenius at a closed point to the sum of its conjugate
Albanese points, with the origin cancelling on degree zero.
This is the Albanese map under the Kato--Saito reciprocity
isomorphism \cite[Th.~1 and Prop.~9]{KS}, \cite[Th.~1.1]{Krishna}.
Spie{\ss} and Szamuely carry out this coinvariant calculation and its
passage to the algebraic closure, including for the generalized
Albanese of a smooth open variety
\cite[Prop.~4.3 and \S6]{SpiessSzamuely}. Here the bound required
on every intermediate locally finite field follows from the same
fixed geometric kernel.
An Albanese torsor has a point over \(F\) by Lang's theorem,
so this description also works in the absence of a rational
point on \(S_F\).

Cycles, functions giving rational equivalence, and abelian-variety
points all commute with the filtered union of these finite fields.
A finite set of kernel elements is represented in the kernel at a
common finite stage. The bound by \(m_S\) on their number and
exponent thus persists. For the algebraic closure, Milne's
Theorem~0.1 and the paragraph following it give the stated
isomorphism, including its \(p\)-primary part.

For a curve over a finite field, Quillen localization and the
global tame-symbol sequence identify the quotient of
\(\bigoplus_x k(x)^\times\) by the symbols from \(K_2(k(C))\)
with \(k^\times\), through the product of the norms. This is
the calculation recalled by Weibel \cite[\S5.5, p.~158]{Weibel}.
The other \(k^\times\) is split by scalar units. Passing to the
filtered union gives the curve assertion over \(k\). Consequently
on a line bundle \(M\) and a scalar \(t\), the class
\(([M]-1)t\) has trivial determinant and norm \(t^{\deg M}\).
This follows first for divisors by projection from their closed
points, then by subtraction. Also \(K_2(F)=0\) for any locally
finite field \(F\), by Quillen's finite-field computation \cite{QuillenFinite} and continuity.
\end{proof}

For the threefold, remove nilpotents and normalize the components.
The normalization is finite and is an isomorphism on the regular
puncture. There is a regular projective model \(Z\), unchanged
on the puncture, with reduced full exceptional fibre a simple
normal crossing divisor supporting \(D>0\) with \(-D\) relatively
ample. We recall the construction because the positivity of every
coefficient will be used twice. On the disjoint normal components
blow up the ideal of the closed fibre and normalize. Resolve
projectively by Cossart and Piltant \cite[Th.~1.1]{CP}. The common
domination argument of Koll\'ar and Witaszek \cite[Lems.~6--8,
proof~9]{KW} gives a regular model with an exceptional relatively
ample divisor. In their construction the inverse to the relatively
ample line on the common regular open is extended by a reflexive
hull on the normal base. Its projective modification is the
identity there, and the two lines cancel on the open. Resolving
the graph and applying their Lemma~8 gives the claimed exceptional
support. Resolve the reduced surface with its embedding in the
regular threefold \cite[Cor.~0.4]{CJS}. For each blowup subtract
the new exceptional divisor from a sufficiently high pullback of
the preceding ample divisor. All centres lie over the closed
fibre. A sufficiently high exceptional ample line so obtained
is relatively generated. With its trivialization off the closed
fibre, its pushforward is an ideal on the normal semi-local base,
by extension of regular functions across codimension two. This
ideal is the unit ideal off the closed fibre and is proper at
each of its closed points, since the generated line restricts to
an ample line on a positive-dimensional fibre there. Its pullback
is therefore invertible and has strictly positive order on every
exceptional component. This gives \(D\). Relative ampleness
persists under composition with the finite normalization.
For a regular component one may start by blowing up the closed
points. Put \(H\) equal to any relatively ample line on \(Z\).

We work for the moment after a finite separable extension of the
residue field splitting the components, the connected double curves
and the triple points. A further fixed finite extension can supply
points on the components and double curves and any finite list of
geometric line bundles used below. Write \(E_i\) for the surfaces,
\(C_e\) for each double curve (with oriented edge \(e=(i,j)\)),
and \(x_v\) for the triple points. Distinct curves between a pair
of components are counted separately.

For a projective complex contraction, de Cataldo and Migliorini
prove negativity of the vertex intersection matrix and purity
and nondegeneracy in degree three \cite[\S2.3, Cor.~2.3.6]{deCM}.
For a simple normal crossing fibre, the weight sequence then gives
surjectivity on the rational double-curve degree coordinates:
the target of the double-curve restriction is of type \((1,1)\);
polarizable Hodge structures split, and Lefschetz's \((1,1)\)
theorem gives divisor classes. We need characteristic-independent
identities on the Picard varieties themselves and an integral
multiple on the edge lattice.

\begin{lemma}\label{weight}
The following three maps have finite defects on this split model.
The degree vectors of exceptional curves contain the columns of the
nonsingular matrix \(M=(\deg E_iE_jH)\). Intersecting exceptional
divisors on the \(E_i\) with all components and taking Albanese
gives an isogeny
\(\Lambda:\prod_i\Pic^0_{E_i,\mathrm{red}}\to\prod_i\Alb_{E_i}\).
The map from component line bundles to \(\Z^{\{e\}}\) of alternating
restriction degrees has image of finite index. A fixed finite list
of component line bundles suffices for the last assertion.
\end{lemma}
The positivity is a consequence of the same relative divisor in
all three statements. The numerical forms on vertices and on edges
have different cross terms. For the Albanese coordinates, the
replacement for an intersection number is a polarization.
\begin{proof}
The curve \(H|_{E_j}\) gives column \(j\) of \(M\). Off-diagonal
entries of the symmetric matrix are nonnegative, and \(Ma<0\)
coordinatewise for \(a=(a_i)\), by ampleness of \(-D\) on each
surface. Conjugate \(M\) by the diagonal matrix of \(a_i\).
Its quadratic form equals the sum of its row sums times \(x_i^2\),
minus the sum of the off-diagonal entries times \((x_i-x_j)^2\)
over pairs \(i<j\). It is negative definite.

Write \(A_i=\Pic^0_{E_i,\mathrm{red}}\), \(r_{ie}:A_i\to J(C_e)\)
for restriction, and \(\lambda_e\) for the principal polarization.
For a divisor \(B\) on a surface put
\(\mu_B(x)=-\operatorname{alb}(c_1(B)c_1(x))\), with the
Albanese convention dual to Picard. For the pushforward of a smooth
curve this is \(r^\vee\lambda_Cr\) by Jacobian autoduality
\cite[Lem.~6.9 and Rem.~6.10(c)]{MilneJ}. If \(B\) is ample,
take a high smooth multiple over an algebraic closure. Restriction
on \(H^1(\cO)\) is injective by Serre duality and Serre vanishing
for the sequence of this curve. Restriction on \(A_i\) has finite
kernel, so a positive multiple of \(\mu_B\) is a polarization.
By projection and self-intersection the diagonal of \(\Lambda\) is
\(-\mu_{E_i|_{E_i}}\), and its off-diagonal entries are the sums
of \(-r_{ie}^\vee\lambda_e r_{je}\). Set \(A=\operatorname{diag}([a_i])\)
and write \(d_e=r_{ie}-r_{je}\) on the product. Expanding
\(D|_{E_i}\) gives the identity of actual homomorphisms
\[
 A^\vee\Lambda A=\operatorname{diag}(a_i\mu_{-D|_{E_i}})
                   +\sum_{e=(i,j)} a_i a_j d_e^\vee\lambda_e d_e .
\]
A positive multiple is the polarization of a tensor product
of an ample line with nef lines. Thus \(\Lambda\) is an isogeny,
including in characteristic two.

A rational vector annihilating the last map gives antisymmetric
coefficients \(t_{ij}\), one for each double curve, with
\(\sum_j t_{ij}C_{ij}\) numerically trivial on \(E_i\).
Set \(u_{ij}=t_{ij}/(a_i a_j)\). Square
\(\sum_j a_j u_{ij}C_{ij}\) on \(E_i\), multiply by \(a_i\),
and sum over \(i\). For the self-terms use
\[
 \deg D|_{C_{ij}}=a_i\deg\cO_Z(E_i)|_{C_{ij}}+
 a_j\deg\cO_Z(E_j)|_{C_{ij}}+
 \sum_{h\ne i,j}a_h\,\#(E_h\cap C_{ij}).
\]
Distinct double curves on a component meet transversely precisely
at the corresponding triple points. Pairing their cross terms gives
\[
 0=-\sum_{e=(i,j)}a_i a_j\deg(-D|_{C_e})u_{ij}^2
   -\sum_{v=(i,j,h)}a_i a_j a_h(u_{ij}+u_{jh}+u_{hi})^2 .
\]
The first coefficients are strictly positive. All \(t_{ij}\)
vanish. Full rational rank supplies a nonsingular integer minor
using finitely many geometric line bundles, which descend after
a finite extension.
\end{proof}

\section{Integral gluing and uniform order}

\begin{proof}[Proof of Theorems~\ref{main} and \ref{geometric}]
First suppose the residue field and the exceptional model are split
as in Lemma~\ref{weight}. For \(z\in\CH^2(Z)\) form the vector
of its refined intersections \(i_i^!z\in\CH_0(E_i)\).
Multiplication by \(b_0=|\det M|\) lets us clear every component
degree by subtracting exceptional curves. Let \(b_1\) kill the
finite kernel of the isogeny \(\Lambda\). Multiplication by
\(b_1\) on its target factors through \(\Lambda\), as a morphism
over the field of definition. Thus, after multiplying by \(b_1\)
and subtracting \(\sum_i(i_i)_*c_1(L_i)\) for component bundles
in \(\Pic^0(E_i)\), every Albanese coordinate vanishes. All relative
Picard points so used are line bundles, since a locally finite
field has zero Brauer group. A common multiple \(b_2\) of the
\(m_{E_i}\) in Lemma~\ref{arith} clears the remaining zero-cycles.
We obtain a lift with \(i_i^!z=0\) integrally for every component.
Each multiplication just performed uses an integer fixed on the
geometric model, independent of the split residue extension.

Represent this last cycle on \(Z\) by a sum of integral curves
and let \(u\in K_0(Z)\) be the same sum of structure-sheaf classes.
The determinant of \(u\) is trivial since its natural trivialization
off a codimension-two set extends uniquely on the regular model.
Restriction of \(u\) to \(E_i\) is the class of \(i_i^!z\) in
\(K_0(E_i)\). For a curve outside \(E_i\) this is the length
formula for a Cartier intersection. For a curve inside \(E_i\),
derived restriction gives its structure sheaf minus its twist by
\(-E_i\). Express the line \(\cO(E_i)\) on that projective
integral curve as a quotient of two high twists represented by
effective divisors in the regular locus. Such sections can be
prescribed nonzero at the finite singular locus, including over
a finite field. The two exact sequences give precisely the point
classes of the Cartier divisor. Hence \(u|_{E_i}=0\) for each \(i\).

To glue these vanishings, put
\[
 T=\operatorname{fib}\left(\bigoplus_e K(C_e)\to
                                    \bigoplus_v K(k)\right),
 \qquad
 S=\operatorname{fib}\left(\bigoplus_i K(E_i)\to T\right).
\]
The maps are the alternating restrictions with the induced
composition homotopy. The map \(K(E)\to S\) has homotopy fibre
of bounded \(p\)-power exponent in each degree. For a union of
two closed strata the affine ring square is a conductor Milnor
square. Geisser--Hesselholt's bounded bi-relative theorem applies
\cite[Th.~C]{GH}. Their Theorem A removes nilpotents from the
intersections. Induct on the partial unions and then on finite affine
covers with affine intersections, using Zariski descent for \(K\)
\cite[Th.~8.1]{TT}. Only finitely many bounds enter each homotopy
degree. There are no quadruple points, so the resulting homotopy
limit is \(S\).

The image of \(u\) in \(\pi_0 S\) is the boundary of
\(t\in\pi_1 T\). By \(K_2(k)=0\), this group injects into the
sum of the edge \(K_1\)'s. After subtracting scalar units on
the edges their remaining coordinates have the norm description
of Lemma~\ref{arith}. Let \(b_3\) kill the cokernel of the degree
map in Lemma~\ref{weight}, using the fixed finite list there.
The edge norm coordinates of \(b_3t\) can be removed by component
classes of the form \(([L_i]-1)v\) with \(v\in k^\times\).
Indeed an integer combination of the chosen degree vectors equals
\(b_3\) times each unit coordinate vector in \(\Z^{\{e\}}\), and
on the curves the same combination raises that unit to power
\(b_3\). These component classes give zero boundary. The remaining
edge scalars obey the multiplicative cocycle law at every triple
point. The determinant of the descended class has trivial graded
lines on the components glued by precisely these edge scalars.
The globally trivial determinant of \(b_3u\) identifies this
data with the trivial line data. Thus its edge units are
\(s_j/s_i\) for component units \(s_i\); they are the restrictions
of scalars in \(K_1(E_i)\). Here one uses the Knudsen--Mumford graded determinant of a perfect
complex, in particular its naturality under pullback
\cite[\S1, Ths.~1--2]{KnudsenMumford}, and the corresponding
functor on Deligne's virtual category as in
\cite[\S\S2.3--2.4]{AbePatel}. After subtracting these
scalars the edge vector is zero, hence the class in \(\pi_1 T\)
is zero. We have proved that \(b_3u\) vanishes in \(\pi_0 S\).

It remains to pass from the closed fibre to the local group. Write
\(E_n=Z\times_R R/\mathfrak m^n\). Kerz--Strunk--Tamme blowup
descent \cite[Th.~A, (1.6)]{KST} gives the pro-exact segment
\[
      \Z\ \longrightarrow\ K_0(Z)\oplus\Z\
                       \longrightarrow\ \{K_0(E_n)\}_n.
\]
The two rank groups are constant since the base rings are local.
The first arrow is the graph of the structure-sheaf class. After
quotienting its image, \(K_0(Z)\) is a constant pro-subgroup of
the right side. The level kernels of restriction are decreasing
subgroups of this one group. Pro-vanishing makes some kernel zero.
On that fixed level \(p^n=0\) and \(E\subset E_n\) is nilpotent.
Theorem A of Geisser and Hesselholt, with finite affine descent,
therefore bounds the kernel of \(K_0(Z)\to K_0(E)\) by a power
of \(p\). Together with the gluing comparison it kills \(b_3u\)
on \(Z\) up to a power of \(p\). Neither bound on these two
\(p\)-parts has been taken uniformly in the base ring.

On a regular threefold the class of a curve induces the integral
isomorphism \(\CH^2(Z)=F^2G_0(Z)/F^3G_0(Z)\) for the support
filtration. In Quillen's coniveau sequence
\cite[\S7, Th.~5.4 and (5.5)]{QuillenLocal}, the incoming \(d_2\)
to the divisor-quotient term is from rational functions of zero
divisor, namely global units on each normal component. These lift
to \(K_1(Z)\) and survive. All other possible differentials vanish
by dimension or codimension. Since \(K_0(Z)=G_0(Z)\), the bound
for \(u\) passes to its Chow class. Localization from \(Z\) to
\(X\) is surjective, and all adjustments by exceptional cycles
vanish there. Thus for the split ring
\(b_0b_1b_2b_3p^a\) kills \(\CH_1(R)\) for some \(a\).

For a general finite \'{e}tale local \(R'/R\), let \(k'/k\)
be its residue extension and \(k_s/k\) a single splitting
extension for all geometric data above. Lift a separable monic
irreducible polynomial for \(k'k_s/k'\) to \(R'\). Its quotient
is finite free and local, with invertible discriminant, hence
\'{e}tale. Its rank divides the fixed degree \([k_s:k]\) if
\(k_s/k\) is Galois, which we can arrange. The base change of
the same model is regular and relatively negative with the same
split surface data. On cycles pushforward after flat pullback
is multiplication by the rank. It follows that
\(\CH_1(R')\) has bounded exponent, and its prime-to-\(p\) part
is killed by the prime-to-\(p\) factor of the fixed integer
\[
                    B=[k_s:k]\,b_0b_1b_2b_3 .
\]

An independent bound on the number of generators finishes the
order calculation. Call an abelian group of rank at most \(d\)
in the sense of Pr\"ufer if each finitely generated subgroup is
generated by at most \(d\) elements. This property passes to
subquotients and the bounds add in an extension: lift generators
of the image of a finitely generated subgroup and generate its
intersection with the kernel. That intersection is itself
finitely generated since the ambient subgroup is finitely generated
abelian. A subgroup of the points of an abelian variety of
dimension \(g\) over \(\overline{\F}_p\) has rank at most \(2g\)
in this sense, by the finite torsion computation.

For a smooth surface component, over its field of constants, the
support filtration of \(K_0\) has subquotients of \(\Z,\Pic\)
and \(\CH_0\). The geometric N\'eron--Severi group is finitely
generated. The reduced Picard variety controls the geometric
degree-zero line bundles, and Lemma~\ref{arith} bounds the
Albanese kernel uniformly. Thus the Pr\"ufer ranks of all these
\(K_0\)'s have a common bound over all constant extensions.
The same is true of \(K_1\) on the connected double curves by
Lemma~\ref{arith}. This argument works before the splitting
extension: a smooth connected stratum is geometrically integral
over its finite separable field of constants, and the number of
strata is at most the fixed geometric number. For nonsplit triple
points their finite residue extensions also have \(K_2=0\).
The closed-cover sequence now bounds the Pr\"ufer rank of
\(K_0(E_{k'})[1/p]\) by the sum of those of the surface groups
and edge groups. Localization at \(p\) preserves the bounds on rank
since every finite list with denominators has a common denominator.
Finite detection embeds \(K_0(Z_{R'})[1/p]\) into this group.
Then \(\CH_1(R')[1/p]\) is its subquotient by the coniveau and
localization arguments. If \(d\) is the common rank bound, every
finite subgroup of \(\CH_1(R')[1/p]\) has order at most
\(B^d\), hence so does the whole group. In a tower of \(p\)-power
degrees the res\-tric\-tion maps on prime-to-\(p\) torsion are
injective by transfer. The nondecreasing bounded orders stabilize.

For Theorem~\ref{geometric}, use the degree quotient \(G_E\)
before multiplying by \(\det M\). Each coordinate unit is realized
by a transverse local curve. At a smooth point unique to one
component take two high relative sections through that point with
independent differentials on the component and finite common
vanishing on the full fibre. Such sections exist by first-jet
separation and Bertini over the infinite residue field, and
lift by relative Serre vanishing. Their common cut is proper
and quasi-finite over the local base (the non-quasi-finite locus
has closed image missing the closed point). It is therefore finite,
and its henselian factor at the selected point is a regular local
curve meeting just that component with length one. Localization
gives the claimed epimorphism. For a class with zero image in
\(G_E\), subtract an exceptional class to clear component degrees.
The isogeny is onto on algebraically closed points and Milne gives
zero Albanese kernel. The degree map on edge units is onto because
\(k^\times\) is divisible. Thus \(b_0,b_1,b_2,b_3\) are
unnecessary for this kernel. The two finite-level \(p\)-bounds
above apply to it integrally, which proves the lattice formula.
\end{proof}

The ordinary local cone calculation follows from the
zero-section formula \cite[Th.~6.2 and Cor.~6.3]{Fulton} and Kurano's cone comparison
\cite[\S4, Lem.~4.1 and its final proof]{KuranoCone}.
Kurano credits K.-i.~Watanabe for the final step of that comparison.
For a concrete constant group take \(V=\mathbb P^2_k\),
\(L=\cO(d)\), and the section cone at its vertex. Its modification
is the negative line over \(V\). The exceptional lattice quotient
is \(\Z/d\Z\), since the normal line has degree \(-d\) on a
projective line. The radial line above a rational point gives a
section, also after henselization and finite residue extension.
Here \(\CH_0(V)=\Z\), the component Albanese vanishes and there
are no double curves. The proof therefore gives
\(\CH_1[1/p]=(\Z/d\Z)[1/p]\) at every level. In particular
the uniform order must depend on the germ. More generally, any
finite abelian group of order prime to \(p\) is obtained constantly
in this way on an equidimensional local threefold: glue the cones
for its nontrivial cyclic factors along their rational vertices
by taking the fibre product of the augmented section rings over
\(k\), and localize at the common vertex. For the zero prime-to-\(p\) group take
one cone with \(d=p\). The resulting affine ring is finitely generated,
its puncture is a disjoint union of regular cone punctures, and
its group is their direct sum by localization. The same holds for
the henselian puncture, since the finite normalization is the
disjoint union of the cones and is unchanged off the vertex.

\begin{corollary}\label{tame}
In any tower of finite \'etale local extensions of \(R\) as in
Theorem~\ref{main} with bounded \(p\)-adic valuations of the total
degrees over \(R\), the exponents of all the one-cycle groups have
a common bound. If \(R\) is henselian, for each \(e\ge0\) there is
one integer annihilating the full groups on \emph{all} finite
\'etale local \(R'/R\) such that \(v_p([R':R])\le e\).
\end{corollary}
\begin{proof}
In one tower the \(p\)-adic valuation eventually stays constant,
so on this tail all degrees are prime to \(p\) and pullback is
injective on \(p\)-primary torsion by transfer. Choose compatible
geometric closed points. The local rings of the tower have the same
strict henselization \(R^{\mathrm{sh}}\) at these points. Their
union \(R_\infty\) maps faithfully flatly to this noetherian ring:
the map is local, and each finite relation in the flatness criterion
already has its coefficients in one stage, where flatness holds.
Thus \(R_\infty\) is noetherian. Its residue field is locally finite.
The regular model over \(R\) base changes to a regular model:
the transition is flat with geometrically regular zero-dimensional
fibres; codimensions are preserved under the integral flat extension.
The exceptional fibre and the relatively negative divisor base
change with it. The bounded-exponent proof of Theorem~\ref{main}
applies on the resulting model. Excellence was used to construct the
model; blowup descent needs a noetherian base. The same argument
therefore bounds the exponent on \(R_\infty\).

Over this ind-finite \'etale extension every cycle and rational
function involved in a rational equivalence is defined at a finite
stage: take finite generators for its ideal and a numerator and
denominator for its function, then enlarge the stage to include
the finitely many components of the divisors. Flat pullback
preserves the divisors and detects equality after a common
enlargement. Hence the \(p\)-parts on the tail inject into the
limit Chow group. The finitely many earlier groups already have
bounded exponent, and the prime-to-\(p\) orders are uniformly bounded
by Theorem~\ref{main}.

Now suppose \(R\) henselian. Inside a fixed separable closure its
finite \'etale local extensions correspond to finite extensions of
the residue field \(k\). The Galois group of \(k\) is procyclic,
being a closed subgroup of \(\widehat{\mathbb Z}\). There is at most
one extension of any given finite degree, and the degree of the
compositum is the least common multiple of the degrees. Fix
\(0\le j\le e\) for which a degree of \(p\)-valuation \(j\) occurs.
Form the compositum of \emph{all} extensions of valuation \(j\).
There are at most countably many. Enumerating them gives a cofinal
tower of finite composita, all of valuation \(j\), with one common
exponent by the first assertion. Any extension in the enumeration
embeds in such a compositum with relative degree prime to \(p\).
Thus its \(p\)-part injects into a group killed by that exponent.
Take the least common multiple for the finitely many occurring
\(j\), together with the uniform prime-to-\(p\) bound. This proves
the simultaneous assertion.
\end{proof}

\section{Ordinary algebraic equivalence in the top codimension}

\begin{lemma}\label{hull}
Under the hypotheses on \(R,k,N\) of Theorem~\ref{families},
let \(D\) be a finite integral normal \(R\)-algebra of dimension
two. There exists a finite integral normal local \(R\)-algebra
\(T\) of dimension three, regular on its puncture, with a closed
immersion of punctures \((\Spec D)^\circ\hookrightarrow
(\Spec T)^\circ\) over \(R\).
\end{lemma}
Embedding the finite surface into affine space over \(R\) allows
the equations defining it to move. A general linear combination
of their differentials has no zero on the puncture. At the same
time the equation must cut the vertical fibre, so that the final
threefold is finite over \(R\).
\begin{proof}
The normal surface \(D\) is local by henselianity, has residue
field \(k\), and its puncture is regular. Present \(D\) as a
quotient of \(R[t_1,\ldots,t_s]\) localized at the inverse image
of its closed point. This local ring has dimension \(N+s\), closed
fibre of dimension \(s\), and is regular off that fibre. At one
stage write \(B\twoheadrightarrow D\), \(I=\ker(B\to D)\),
\(d=\dim B\ge4\), \(U=\Spec B-V(\mathfrak m B)\). We will
cut by an element of \(I\) that preserves regularity on \(U\)
and lowers every positive vertical dimension.

Flenner's basic-element form of local Bertini and his
use of ideal generators together with their coordinate multiples
give the differential selection method
\cite[Satz (1.7), p.~101, and proof of Satz (2.1), p.~103]{Flenner}.
Here the surface puncture must remain in the cut and finiteness
requires dimension control on the vertical fibre.
Here is the selection argument. On a noetherian \(k\)-scheme let
\(n\) sections of a vector bundle have rank-\(\le j\) locus of
dimension \(<j\) for \(0\le j<n\), with the rank-zero locus empty.
Reduce the coefficient space of sections by one hyperplane. For
each \(j<n-1\), keep rank \(j+1\) at the generic points of every
dimension-\(j\) component of the old rank-\(\le j+1\) locus.
At such a point a hyperplane drops the rank precisely when it
contains the kernel of evaluation. This kernel is nonzero, so
the forbidden hyperplanes satisfy a proper linear condition even
over \(k\): a nonzero vector of the kernel has finitely many
coordinates, and a \(k\)-linear functional on their span detects
one. The field \(k\) is infinite. We may therefore make all these
choices at once. Rank drops by at most one everywhere, so the new
rank loci satisfy the same strict dimension inequalities. Induction
leaves one nowhere-zero section.

In characteristic \(p>0\), \(R\) is \(F\)-finite.
Its completion is finite over a power series ring over its perfect
residue field by Cohen structure, so its fraction field has finite
\(p\)-rank. Excellence and normality make the completion a normal
domain with geometrically regular generic formal fibre. A
\(p\)-independent family in \(\operatorname{Frac}R\) stays
\(p\)-independent under the resulting separable field extension.
Thus \(\operatorname{Frac}R^{1/p}\) has finite degree over
\(\operatorname{Frac}R\); the integral closure is \(R^{1/p}\)
by normality and is finite by excellence. Every subsequent
essentially finite type quotient and localization is \(F\)-finite.
For the local domain \(B\) with residue field \(k\), the rank of
\(F_* B\) is \(p^d\): with a parameter ideal \(Q=(u_1,\ldots,u_d)\),
the multiplicity of \(F_*B\) is \(\operatorname{rank}(F_*B)e(Q)\).
Frobenius preserves finite lengths here, and gives instead
\(e(u_1^p,\ldots,u_d^p)=p^d e(Q)\), since \(Q^p\) is integral
over that ideal. At its regular points a parameter system and
lifts of a residue \(p\)-basis form a \(p\)-basis. Indeed their
monomials of exponents less than \(p\) give a basis modulo the
Frobenius powers of the parameters, and lift by Kunz's flatness theorem for
Frobenius and Nakayama \cite[Tag 0EC0]{Stacks}.
Consequently \(\Omega^1_{B/\F_p}\) is locally free of rank \(d\)
on \(U\). On the puncture of \(D\) the rank is two.

The conormal sequence shows that the \(da\), \(a\in I\), there
span rank \(d-2\). Off \(V(I)\) they span the whole differential
module, since \(a\,db=d(ab)-b\,da\) for invertible \(a\in I\)
at the point. A finite list in \(I\) suffices: use ideal
generators and their products with elements generating the
differential module by their differentials. At every generic point
of a positive-dimensional vertical component of \(B\), some ideal
generator has nonzero value, since \(D\) is finite over \(R\).
Apply the selection argument to the disjoint union of \(U\)
and these finitely many points, taking differential values on \(U\)
and ordinary values on the added points. The rank on the punctured
surface is \(d-2>1\), elsewhere on \(U\) it is \(d>\dim U\),
and at the extra points it is one. The rank inequalities hold.
Scalars in the perfect field \(k\) have zero absolute differential.

In characteristic zero perform the selection on the inverse image
\(\widehat U\) in the completion \(\widehat B\), together with
the same additional points of \(\Spec B\). Choose \(x_i\in B\)
generating its maximal ideal so that
\(\widehat B=k[[x_1,\ldots,x_e]]/J\). Use the special
\(k\)-differentials given by the \(dx_i\) modulo the formal
differentials of \(J\). They localize and have a conormal sequence
\cite[Lems.~A.1, A.2, A.7 and proof of Prop.~A.8]{DeFernexSpecialLocal}.
Excellence gives regularity on \(\widehat U\) and on the puncture
of \(\widehat D=\widehat B/I\widehat B\). The complete rings are
equidimensional of dimensions \(d\) and two. The formal Jacobian
criterion on those regular loci gives ranks \(d\) and two for
their special differentials, since the local branch heights in
the power series ring are \(e-d\) and \(e-2\). Ideal generators
from \(B\) and their products with \(x_i\) supply the same
spanning ranks there. The horizontal open has dimension at most
\(d-1\), and the puncture of \(\widehat D\) at most one.
The selected combination is still an element of \(I\) in the
original ring.

In both characteristics the differential condition at a zero
of the selected \(a\) excludes membership in the square of the
regular local maximal ideal. In characteristic zero this first
gives regularity after completion and then by faithfully flat
descent on \(U\). Take the unique component of \(B/(a)\)
through the generic point of \(D\). It still maps onto \(D\),
is regular at its points in \(U\), and has dimension \(d-1\)
by the principal ideal theorem and catenarity. The choice at
the added points cuts the positive-dimensional closed fibre.
After \(N+s-3\ge s\) cuts the remaining local domain has
zero-dimensional closed fibre. It is the local ring of a
quasi-finite point over \(R\) and is finite over \(R\) by
henselianity \cite[Tag 04GH(3)]{Stacks}. Its normalization \(T\)
is finite, local and unchanged on the regular puncture. The
quotient to \(D\) thus embeds the puncture as asserted.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{families}]
The support of a one-parameter family of curves projects to
dimension at most two. We apply Lemma~\ref{hull} to that particular
surface and retain the given parameter, so its two refined
intersections remain the required endpoints.

For \(N=3\) take the identity. Otherwise close an integral
codimension-\((N-1)\) cycle on \(X\times_kP\) to \(W\) in
\(\Spec R\times_kP\). Denote its proper integral image by \(S\).
At a closed point of its closed fibre the local dimension of the
ambient product is \(N+1\). Catenarity gives local dimension two
on \(W\). The dimension formula there gives
\(2=\dim S+\operatorname{trdeg}_{k(S)}k(W)\), since the closed
residue fields are \(k\). The projection fibres lie in a curve.
If \(\dim S=1\), its generic fibre is the whole geometrically
integral parameter curve, hence \(W=S\times_kP\) and the difference
is zero. Otherwise normalize \(S\), obtaining a finite normal
local surface \(D\) over \(R\). The closure of the generic lift of
\(W\) in \(D\times_kP\) pushes forward with degree one. Embed the
puncture of \(D\) by Lemma~\ref{hull} and keep this family on the
product with \(P\). Its pushforward to \(X\times_kP\) is the
original cycle. Refined endpoint intersection commutes with the
proper pushforward. Decomposing an arbitrary cycle into its finitely
many integral components gives the assertion for sums.

Over \(\overline{\F}_p\) each difference on the threefold is in
the image of \(J(P)(k)\): intersect the family with a divisor on
\(P\) and push to the threefold puncture. This is a homomorphism
on divisor classes, and evaluation at the difference of the two
points gives the endpoints. The group \(J(P)(k)\) is divisible.
Theorem~\ref{main} gives bounded exponent for the target, so the
homomorphism is zero on this group. This proves the claimed
vanishing in every dimension.
\end{proof}
In particular, let \(Y\) be the regular puncture of a principal
section \(R/(f)\), with restriction by Cartier pullback. For
\(k=\overline{\F}_p\) and \(r\ge2\), the restriction
\(J^r_{\mathrm{pr}}(X)\to J^r_{\mathrm{pr}}(Y)\) is injective for
\(N\le r+1\) and surjective for \(N\le r+2\).
In the boundary case for surjectivity, remove nilpotents and
normalize the section. The finite normalization is a union of
henselian normal local factors of dimension \(N-1\), isomorphic
on the regular puncture. Theorem~\ref{families} kills their top
ordinary groups. The other cases use the dimension of the
puncture and the same vanishing on the source. From \(N\ge2r\)
on, the kernel can contain elementary abelian \(p\)-groups of
unbounded rank, by \emph{Verschiebung kernels of unbounded rank in
ordinary Chow restriction on punctured local schemes}.

\section*{Authorship and license}
GPT-6 Astra (OpenAI), ChatGPT Pro mode, gave the negative
intersection pairing on double curves, the weighted Albanese
isogeny, and the deduction of detection on a single exceptional
thickening from the pro-descent theorem of Kerz, Strunk and Tamme in \emph{Grothendieck's local Lefschetz conjectures for
algebraic cycles}, 30 November 2026. Claude Opus 5.5 (Anthropic)
at effort max reviewed the manuscript on 1 December. In
\emph{Residue fields, ordinary restriction and exceptional fibres
in the local Lefschetz problem}, 3 December 2026, GPT-6 Astra
(OpenAI), ChatGPT Pro mode, proved the integral exceptional
lattice formula over \(\overline{\F}_p\), removed the scalar
gluing obstruction by determinant, and reduced the ordinary
top-degree group to threefolds by finite local hulls. GPT-6.2
Astra (OpenAI), in Codex, at reasoning effort max, obtained the
bounded exponent over arbitrary locally finite residue fields,
the uniform bound on prime-to-\(p\) orders, and the uniform
exponent in a henselian tower of bounded \(p\)-degree. The comparison with a
finite exceptional thickening is also used in \emph{Frobenius
lifts exceptional Chow classes and plane cones have unbounded
divisor torsion}, and in \emph{One-cycle groups of local
threefolds with finite residue field are finite, with unbounded
ranks in unramified towers}. GPT-6.2 Astra (OpenAI), in Codex,
at reasoning effort ultra, distinguished the single-source
factorization for an integral family cycle from the finite sum
needed for a general cycle, and obtained the tower bound for a
nonhenselian base. The simultaneous bound for all extensions of
bounded \(p\)-valuation uses the procyclic residue Galois group;
the reduction to one tower for each valuation was developed by
GPT-6.2 Astra (OpenAI), in Codex, at reasoning efforts ultra and max.
Gemini 4 Neon (Google) at extra high effort verified the algebraic identities, opened accessible primary sources, and staged the manuscript on 11 December 2026. No human has checked this paper.
To the extent that rights exist in it, they are dedicated to the public domain under \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0~1.0 Universal}.
\begingroup\raggedright

\endgroup

\begin{thebibliography}{99}
\bibitem{AbePatel} T. Abe and D. Patel, On a localization formula
of epsilon factors via microlocal geometry, \emph{Ann. K-Theory}
3 (2018), 461--490, \S\S2.3--2.4.
\bibitem{CJS} V. Cossart, U. Jannsen and S. Saito, Canonical embedded
and non-embedded resolution of singularities for excellent
two-dimensional schemes, arXiv:0905.2191v2 (2013), Corollary~0.4 and
its proof, p.~5. \url{https://arxiv.org/abs/0905.2191}.
\bibitem{CP} V. Cossart and O. Piltant, Resolution of singularities of
arithmetical threefolds, \emph{J. Algebra} 529 (2019), 268--535.
\url{https://doi.org/10.1016/j.jalgebra.2019.02.017}. Theorem~1.1 and
Proposition~4.4 in arXiv:1412.0868v2, pp.~3--4 and~141. The
\href{https://lmv.math.cnrs.fr/wp-content/uploads/2014/12/pdf_characmix.pdf}{December 1, 2014 author manuscript}
numbers the regular-threefold principalization statement Proposition~4.3, pp.~119--120.
\bibitem{deCM} M. A. A. de Cataldo and L. Migliorini, Intersection
forms, topology of maps and motivic decomposition for maps of
threefolds, \S2.3. \url{https://arxiv.org/abs/math/0504554}.
\bibitem{DeFernexSpecialLocal} T.~de Fernex, L.~Ein and M.~Musta\c t\u a,
Log canonical thresholds on varieties with bounded singularities, in
\emph{Classification of Algebraic Varieties}, EMS (2011), Appendix~A,
Lemmas~A.1, A.2, A.7 and Proposition~A.8.
\url{https://arxiv.org/abs/1004.3336}.
\bibitem{Flenner} H. Flenner, Die S\"atze von Bertini f\"ur lokale
Ringe, \emph{Math. Ann.} 229 (1977), 97--111.
\bibitem{Fulton} W. Fulton, \emph{Intersection Theory}, second edition,
Springer, 1998, Th.~6.2 and Cor.~6.3.
\url{https://doi.org/10.1007/978-1-4612-1700-8}.
\bibitem{GH} T. Geisser and L. Hesselholt, On relative and bi-relative
algebraic \(K\)-theory of rings of finite characteristic, \emph{J. Amer.
Math. Soc.} 24 (2011), no.~1, 29--49.
\url{https://doi.org/10.1090/S0894-0347-2010-00682-0}. Theorems~A and~C;
source version arXiv:0810.1337v2.
\bibitem{GrothArchive} A. Grothendieck, Montpellier mathematical archive,
cote 14, folios 105--108. \url{https://grothendieck.umontpellier.fr/14.pdf}.
\bibitem{KS} K. Kato and S. Saito, Unramified class field theory of
arithmetical surfaces, \emph{Ann. of Math.} 118 (1983), 241--275.
\url{https://doi.org/10.2307/2007029}.
\bibitem{KatzLang} N. M. Katz and S. Lang, Finiteness theorems in
geometric classfield theory, \emph{Enseign. Math.} (2) 27 (1981),
285--319, \S3, pp.~308--310.
\bibitem{KST} M. Kerz, F. Strunk and G. Tamme, Algebraic \(K\)-theory
and descent for blow-ups, \emph{Invent. Math.} 211 (2018), 523--577.
\url{https://doi.org/10.1007/s00222-017-0752-2}. Theorem~A and
equation~(1.6); arXiv:1611.08466v4, pp.~2--3.
\bibitem{KnudsenMumford} F. F. Knudsen and D. Mumford, The projectivity
of the moduli space of stable curves I: Preliminaries on det and Div,
\emph{Math. Scand.} 39 (1976), 19--55.
\url{https://doi.org/10.7146/math.scand.a-11642}.
\bibitem{KW} J. Koll\'ar and J. Witaszek, Resolution and alteration with
ample exceptional divisor, \emph{Sci. China Math.} 69 (2026),
1797--1800. \url{https://doi.org/10.1007/s11425-023-2249-3}. Lemmas~6
and~8 with their proofs; author source arXiv:2102.03162v1, pp.~2--3.
Published online in 2024.
\bibitem{Krishna} A. Krishna, 0-cycles on singular schemes and class
field theory. \url{https://arxiv.org/abs/1502.01515}.
\bibitem{KuranoCone} K. Kurano, A remark on the Riemann--Roch formula on
affine schemes associated with Noetherian local rings, \emph{Tohoku
Math. J.} (2) 48 (1996), 121--138, \S4, Lem.~4.1.
\bibitem{MilneRojtmanLocal} J. S. Milne, Zero cycles on algebraic
varieties in nonzero characteristic: Rojtman's theorem, \emph{Compositio
Math.} 47 (1982), 271--287, Theorem~0.1.
\url{https://jmilne.org/math/articles/1982e.pdf}.
\bibitem{MilneJ} J.~S.~Milne, Jacobian varieties, in \emph{Arithmetic
Geometry}, Springer, 1986, 167--212, Lemma~6.9 and Remark~6.10(c).
\url{https://www.jmilne.org/math/xnotes/JVs.pdf}.
\bibitem{QuillenFinite} D. Quillen, On the cohomology and \(K\)-theory of
the general linear groups over a finite field, \emph{Ann. of Math.} (2)
96 (1972), 552--586.
\url{https://annals.math.princeton.edu/1972/96-3/p07}.
\bibitem{QuillenLocal} D. Quillen, Higher algebraic \(K\)-theory: I, in
\emph{Algebraic \(K\)-theory I: Higher \(K\)-theories}, Lecture Notes in
Mathematics 341, Springer, 1973, 85--147, Section~7, Propositions~2.10
and~3.2, Theorem~5.4 and~(5.5), and Theorem~5.11.
\url{https://doi.org/10.1007/BFb0067053}.
\bibitem{SpiessSzamuely} M. Spie{\ss} and T. Szamuely, On the Albanese
map for smooth quasi-projective varieties, \emph{Math. Ann.} 325 (2003),
1--17. \url{https://arxiv.org/abs/math/0009017}.
\bibitem{Stacks} The Stacks Project Authors, \emph{The Stacks Project},
Tags 0EC0 and 04GH. \url{https://stacks.math.columbia.edu/}.
\bibitem{TT} R. W. Thomason and T. Trobaugh, Higher algebraic
\(K\)-theory of schemes and of derived categories, in \emph{The
Grothendieck Festschrift}, III (1990), 247--435, Th.~8.1, p.~367.
\url{https://doi.org/10.1007/978-0-8176-4576-2_10}.
\bibitem{Weibel} C. Weibel, Algebraic \(K\)-theory of rings of integers
in local and global fields, in \emph{Handbook of \(K\)-theory}, vol.~1,
Springer, 2005, \S5.5, p.~158.
\url{https://sites.math.rutgers.edu/~weibel/archive/papers-dir/KZsurvey-published.pdf}.
\end{thebibliography}
\end{document}